\documentclass[11pt]{article}
\usepackage{qrs-paper}
\newtheorem{theorem}{Theorem}
\usepackage{tikz,booktabs}
\definecolor{accent}{RGB}{8,100,100}
\definecolor{warm}{RGB}{165,75,25}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1}\enspace}
\newcommand{\kicker}[1]{\par\medskip\noindent{\sffamily\small\bfseries\color{accent}#1}\par}
\newcommand{\repo}{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3}
\newcommand{\lean}[2]{\href{\repo/lean/lean-4.34.1/Response/Cube/#1.lean}{#2}}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\E}{\mathbb E}
\hypersetup{pdftitle={The final size of the square-free process on the hypercube},pdfauthor={CHAN TIN PING},bookmarksopen=true,bookmarksdepth=2,bookmarksnumbered=true,bookmarksopenlevel=1}
\title{The final size of the square-free process\\on the hypercube}
\author{CHAN TIN PING\thanks{CHAN TIN PING initiated the research programme and contributed to its conceptual framework, particularly the reformulation of random systems and the formulation of queries at appropriate levels of precision. ChatGPT and Codex (OpenAI) developed the mathematical arguments and proofs, formalized the results in Lean~4, and drafted and revised the manuscript.}}
\date{}
\begin{document}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\LARGE\@title\par}\vskip .55em
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}\par}
\makeatother
\maketitle
\pdfbookmark[1]{Theorem 1. The Johnson--Pinto conjecture}{main}
\begin{abstract}
Start with no edges on the \(d\)-dimensional hypercube. Repeatedly add a uniformly chosen missing edge whose addition creates no four-cycle. We prove that the final number of edges is of order \(2^d d^{2/3}(\log d)^{1/3}\) with high probability, as conjectured by Johnson and Pinto. We count early acceptances by merging three searches in time order and stopping as soon as one edge is rejected. For the upper bound we show that a large set of late edges at one vertex is exponentially unlikely to escape all obstructions from pairs of early edges. Both bounds for the successive uniform choices are formalized in Lean~4.
\end{abstract}

\kicker{HOW MANY EDGES SURVIVE?}
The hypercube \(Q_d\) has vertex set \(\{0,1\}^d\). Its edges join strings differing in one coordinate. Every four-cycle is a coordinate square, since the flipped coordinates must occur evenly often and consecutive flips must differ. Write \(M_d\) for the number of edges when the process above runs out of legal choices. We use natural logarithms.

\begin{theorem}[Johnson--Pinto conjecture {\cite[Conjecture 4]{JP}}]\label{th:main}
There are absolute constants \(0<c<C\) such that, as \(d\to\infty\),
\[
\Pr\!\left\{c\,2^d d^{2/3}(\log d)^{1/3}\le M_d\le C\,2^d d^{2/3}(\log d)^{1/3}\right\}\longrightarrow1 .
\]
\end{theorem}

\noindent Give each edge an independent uniform clock in \([0,1]\) and inspect edges in increasing order, skipping illegal ones. This gives the same law \cite[\S1]{JP}. After each inspection the unseen order is uniform. An illegal edge stays illegal, so every legal missing edge is still unseen and equally likely to be the next one accepted.

Johnson and Pinto \cite[Theorem 2]{JP} counted edges that come last in none of their \(d-1\) squares. Such edges always enter. An edge with clock \(x\) passes this test with probability \((1-x^3)^{d-1}\), since the other triples are disjoint. Integration gives order \(d^{-1/3}\), yielding their lower bound of order \(2^d d^{2/3}\) after concentration. To gain the logarithmic factor we must also count edges that come last. They can still enter if every earlier triple contains a rejected edge.

For the upper bound, look at a square one step earlier. If two sides of a square have already entered, at most one of the other two can enter later. Picollelli used this common-neighbour obstruction for the \(C_4\)-free process on the complete graph \cite[\S2.3]{Pic}. In the cube, two neighbours of a vertex have just one other possible common neighbour. We must show that enough of these obstructions occur despite the dependence between nearby squares.

\clearpage
\linespread{1.115}\selectfont
\setlength{\parskip}{.45em}
\section{Two questions about early edges}\label{sec:strategy}
Write \(m=d2^{d-1}\) and \(D=d-1\). Regard the \(m\) cube edges as vertices of a hypergraph whose hyperedges are the squares. This is a regular hypergraph of degree \(D\). It is linear, meaning that two cube edges determine at most one square. Adjacent edges specify the two directions and opposite ones specify the translation between them.

\lead{Why a local comparison is needed.}
The process chooses a random greedy independent set in this four-uniform hypergraph. As noted in \cite[\S1]{JP}, the degree \(D=\Theta(\log m)\) is too small for Bennett and Bohman's hypothesis \(D>m^\epsilon\) for fixed \(\epsilon>0\) \cite[Theorem 1.1]{BB}. Even the linear case in Araujo \cite[Theorem 7.1]{A} assumes \(D>(\log m)^{6+\sigma}\) for fixed \(\sigma>0\). There are also short cycles everywhere. Any three coordinate directions at a vertex give three squares meeting pairwise in three distinct edges. Thus the large-girth estimate of Nie and Verstra\"ete \cite[Theorem 4]{NV} does not apply.

Johnson and Pinto \cite[\S3]{JP} predict the scale by differential equations and point out a difficulty with tracking all edges simultaneously. For instance, if neither endpoint of an edge has yet seen an inspection, the number of three-edge detours between them with two accepted edges is zero. The probability that neither endpoint has seen an inspection by time \(x\) is \((1-x)^{2d-1}\). Even at \(x=d^{-1/3}\) the expected number of such edges is exponential in \(d\). We will estimate one or two decisions at a time.

\lead{How many edges enter early?}
Call an edge \emph{active} if its clock is at most \(\tau\), and write \(S\) for the active edges that enter. Fix
\[
 \gamma=1/136000,\qquad \tau=d^{(\gamma-1)/3},\qquad
 T=\tau D^{1/3}\sim D^{\gamma/3}.
\]
An active edge sees on average \(D\tau^3=T^3\) squares with three other active edges. Exploring every earlier triple recursively could be very expensive. We instead examine the three edges together. The first proof of rejection ends the search for that triple. Section~\ref{sec:work} shows that the expected number of edge clocks read on a comparison tree grows only polynomially in \(T\).

Let \(\alpha\) denote the probability that a root enters by \(\tau\) on that tree, defined precisely in Section~\ref{sec:tree}. Our first estimate already gives the lower bound.
\begin{proposition}[Early count]\label{pr:early}
As \(d\to\infty\),
\begin{equation}\label{eq:early}
 \alpha\sim\left(\frac{\gamma\log D}{3D}\right)^{1/3},
 \qquad \frac{|S|}{m\alpha}\ \longrightarrow\ 1\quad\text{in probability}.
\end{equation}
\end{proposition}
\noindent Counting all active edges in an upper bound would cost a factor of order \(\tau/\alpha\to\infty\). We will use the same estimate for both sides.

\clearpage
\lead{Can many more edges enter at one vertex?}
Fix a vertex \(o\), identify it with \(\varnothing\) by translation and identify vertices with subsets of \([d]\). Fix \(I\subseteq[d]\) of size
\[
 t=\big\lceil Kd^{2/3}(\log d)^{1/3}\big\rceil
\]
for a positive constant \(K\). Let \(L_I\) be the event that all \(t\) edges from \(o\) in these directions are inactive. Each pair \(p=\{i,j\}\subseteq I\) has two \emph{roots}, the edges from \(\{i\}\) and \(\{j\}\) to \(p\). If both roots are in \(S\), the two corresponding edges at \(o\) cannot both enter.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\coordinate (o) at (0,0);
\coordinate (i) at (2,1.05);
\coordinate (j) at (2,-1.05);
\coordinate (p) at (4,0);
\draw[warm,thick,dashed] (i)--(o)--(j);
\draw[accent,line width=1.7pt] (i)--(p)--(j);
\foreach \v in {o,i,j,p}\fill (\v) circle (2pt);
\node[left] at (o) {\(o\)};
\node[above] at (i) {\(\{i\}\)};
\node[below] at (j) {\(\{j\}\)};
\node[right] at (p) {\(\{i,j\}\)};
\draw[accent,line width=1.7pt] (6,.48)--(6.9,.48);
\node[right] at (7,.48) {Both roots enter by \(\tau\).};
\draw[warm,thick,dashed] (6,-.48)--(6.9,-.48);
\node[right] at (7,-.48) {At most one enters later.};
\end{tikzpicture}

{\small\textbf{Figure 1.} A pair of early edges obstructs two late edges at \(o\).}
\end{center}

\begin{proposition}[Missing every obstruction]\label{pr:star}
For an absolute \(c_0>0\), each fixed \(K>0\) and all sufficiently large \(d\), uniformly in \(o\) and \(I\),
\begin{equation}\label{eq:star}
 \Pr\{\text{no pair in \(I\) has both roots in \(S\)}\mid L_I\}
 \le \exp(-c_0t^2\alpha^2).
\end{equation}
\end{proposition}
\noindent The two-root estimate alone does not control a union over all \(\binom dt\) choices. To get \eqref{eq:star}, we test pairs adaptively. When the two roots fail a joint activity test we record only the failure. We do not ask which of the two roots are inactive. This allows a uniform lower bound on the chance of success at the next suitably chosen pair.

\begin{proof}[Proof of Theorem~\ref{th:main} given Propositions~\ref{pr:early} and~\ref{pr:star}]
If at least \(t\) inactive edges enter at \(o\), their directions contain an \(I\) for which \(L_I\) holds and every obstruction is absent. A union bound gives
\[
 \Pr\{\deg_{\rm late}(o)\ge t\}\le
 \exp\!\left(t\log(ed/t)-c_0t^2\alpha^2\right).
\]
Since \(t\alpha^2\sim K(\gamma/3)^{2/3}\log d\), a sufficiently large constant \(K\) makes this at most \(\eta=\exp(-t\log d)\). The expected fraction of vertices with late degree at least \(t\) is at most \(\eta\). By Markov's inequality, with probability at least \(1-\sqrt\eta\) the average late degree is at most \(t+d\sqrt\eta=O(t)\). Hence late edges contribute \(O(2^dt)\) with high probability. Equation~\eqref{eq:early} bounds the early contribution from both sides.
\end{proof}

\clearpage
\section{Acceptance on a regular tree}\label{sec:tree}
To decide if an active edge \(e\) enters, look for a square through \(e\) whose other three edges all arrive earlier and all enter. Such a triple \emph{blocks} \(e\). Deciding whether its members enter poses the same question three times. The square just used cannot block any of the three, since it contains the later edge \(e\).

For comparison, build a rooted tree in which each edge of the cube encountered in this recursion is replaced by a fresh copy. Each node represents one edge and has groups of three children, one group per square. There are \(D\) groups at the root and \(D-1\) elsewhere, omitting the parent square. Assign independent uniform clocks to all nodes. For fixed \(D\) the chance of a decreasing path of length \(n\) from the root is at most \((3D)^n/n!\), even for a prescribed root clock. Thus the decision depends almost surely on a finite part of the tree.

\lead{The tree calculation.}
Use scaled time \(s=D^{1/3}U\) for a clock \(U\). Let \(P(s)\) and \(P_0(s)\) be the conditional probabilities that a nonroot and a root enter, respectively, given arrival at \(s\). Put \(a(s)=\int_0^s P(z)\,dz\). One child arrives and enters by \(s\) with probability \(D^{-1/3}a(s)\). Independence gives
\begin{equation}\label{eq:ode}
 P(s)=(1-a(s)^3/D)^{D-1},\qquad P_0(s)=(1-a(s)^3/D)^D .
\end{equation}
These are the regular hypertree equations of Nie and Verstra\"ete \cite[Lemma 15, (24)--(25)]{NV}. In their notation take \(r=3\) and reverse the weights, so that \(D^{-1/3}a(s)=1-F_{D-1}(1-sD^{-1/3})\). Here we use the equations only up to time \(T\).

\lead{The logarithmic factor.}
Separation of variables gives
\[
 s=\int_0^{a(s)}(1-x^3/D)^{-(D-1)}\,dx .
\]
For \(a=a(T)\ge2\) the last unit contributes at least \(\exp((a-1)^3/2)\). Thus \(a^3=O(\log(2+T))\). On \([0,a]\) the logarithm of the integrand is \(x^3+O((a^3+a^6)/D)=x^3+o(1)\). In particular \(a\to\infty\), since \(T\to\infty\). Bounding \(\int_0^a e^{x^3}\,dx\) above by \(a e^{a^3}\) and below by \(a^{-2}\exp((a-a^{-2})^3)\) gives \(a^3\sim\log T\).

Since \(P_0/P=1-o(1)\) uniformly for \(0\le s\le T\), we obtain the first part of \eqref{eq:early}. The unconditional and conditional root probabilities are
\begin{equation}\label{eq:alpha}
 \alpha=D^{-1/3}\int_0^T P_0(s)\,ds\sim\left(\frac{\gamma\log D}{3D}\right)^{1/3},
 \qquad b=\Pr\{\text{root enters}\mid\text{active}\}=\alpha/\tau .
\end{equation}

\noindent The small conditional probability \(b\) sets the accuracy required of the comparison. For two roots known to be active, the tree prediction is \(b^2\). In the cube even a coupling error tending to zero could dwarf this prediction. We will make that error \(o(b^2)\), uniformly over the two edges.

\clearpage
\section{How much of the tree must we read?}\label{sec:work}
The bound on decreasing paths ensures termination, but summing that estimate gives an exponential in the degree. Our comparison needs a much smaller exploration. The order in which we try to find a rejection matters.

Related joint searches in priority order, with a fresh copy for each occurrence, appear in triangle removal \cite[\S\S3--5]{OAI} and hypergraph matching \cite[\S\S3--5]{Keevash}. Here we merge three lists with different stopping times. An event is timed by the last arrival in a triple.

\lead{Opening a row.}
The \emph{row} of a node is its list of child triples. When opening it, test every triple for joint activity. On a positive answer register all three children and read their clocks, even if they will never be queried recursively. On a negative answer learn only that at least one child is inactive. Among positive triples retain the ones with maximum clock smaller than the node's own clock. Call such a triple an \emph{event} and the maximum its \emph{time}. Sort the events in increasing time. These are the only possible blockers of the node.

\lead{Merging three rows.}
At a root, try events in sequence until one blocks it or the list ends. To resolve an event, open all three children's rows. Repeatedly take the earliest remaining event across the three lists and resolve it recursively. If it blocks its own node, that node is rejected and we can immediately report that the original triple fails to block. Otherwise advance that list and continue. If all three lists run out, all three children enter and the original triple blocks. Each list retains its position. Ties have probability zero. Induction up the finite dependency tree proves correctness.

\begin{center}
\begin{tikzpicture}[x=1cm,y=.67cm,font=\small]
\foreach \j/\arrival/\name in {2/7.9/1,1/5.9/2,0/9.5/3}{
 \node[left] at (-.1,\j) {Child \(\name\)};
 \draw[black!47] (0,\j)--(\arrival,\j);
 \draw[black!60,thick] (\arrival,\j-.16)--(\arrival,\j+.16);
}
\foreach \i/\j/\n in {1/2/1,2.3/0/2,3.6/2/3}{
 \fill[accent] (\i,\j) circle (2.6pt);
 \node[above,text=accent] at (\i,\j+.07) {\scriptsize \n};
}
\foreach \i/\j in {5.3/2,6.6/2,5.25/0,7.5/0,8.3/0}{
 \draw[black!50] (\i,\j) circle (2.3pt);
}
\draw[warm,dashed] (4.5,-.4)--(4.5,2.4);
\fill[warm] (4.5,1) circle (3pt);
\node[above left,text=warm] at (4.52,1) {\scriptsize 4};
\draw[->,black!60] (0,-.72)--(9.85,-.72) node[right,black]{time};
\end{tikzpicture}

\begin{minipage}{.93\linewidth}\small
\textbf{Figure 2.} Events 1--3 fail to block. Event 4 blocks child 2, so this triple cannot block its parent. Open circles go unexamined. Vertical ticks are the children's arrival times.
\end{minipage}
\end{center}

\lead{Finite trees.}
Put \(\beta=1/100\) and \(B=\lceil d^\beta\rceil\). We count one unit for each row opened and one for each registered node, roots included. Stop a capped search as soon as this count exceeds \(B-3\), checking after each row opening or batch of registrations. The count stays at most \(B\). For comparison keep the tree to depth \(B+1\), starting at depth zero. Each active leaf at time \(s\) enters if an independent uniform coin is at most \(P(s)\). Induction using \eqref{eq:ode} preserves the exact probabilities at every interior node. A capped search cannot reach a leaf since every descent requires a row opening.

\clearpage
\begin{lemma}[Cost of the merged search]\label{lem:work}
Assume \(d\ge4\) and \(\tau^3\le1/2\). For one or two independent comparison trees with prescribed active root clocks, let \(W\) be the total count for the uncapped search. Uniformly in the root clocks and the finite truncation depth with the coin convention above,
\begin{equation}\label{eq:work}
 \E W\le 20(2+d\tau^3)^{135}.
\end{equation}
\end{lemma}
\begin{proof}
We give the polynomial estimate in scaled time. Appendix~\ref{app:work} keeps explicit constants for \eqref{eq:work}. Fix a path of \(n\) recursively examined events, choosing one continuing child at each event, including the last. In scaled time the successive maxima satisfy
\[
 T\ge t_1>\cdots>t_n>t_{n+1}=0 .
\]
Consider one step with \(t=t_k\), \(s=t_{k+1}\). The node whose event we examine has no blocker before \(t\) among its other groups. This condition has probability at most \(2P(t)\). Removing one group divides by \(1-a(t)^3/D\ge1-\tau^3\ge1/2\).

The two siblings of the continuing child must both have had no blocker through \(\min(s,z)\), where \(z\) is the sibling's arrival time. Otherwise the merge would have stopped before the next path event. At the last step this condition is vacuous. Given the path triples' clocks, all these necessary tests at all steps use disjoint branches. A sibling integrated up to \(t\), temporarily omitting the clock density \(D^{-1/3}\), contributes
\begin{equation}\label{eq:sibling}
 J(s,t)=\int_0^t P(\min(s,z))\,dz=a(s)+(t-s)P(s)
 \le\frac{1+t}{1+s}(1+a(s)).
\end{equation}
Here \(sP(s)\le a(s)\) by monotonicity and \(P(s)\le1\). This dependence on the \emph{next} event time is the benefit of merging the lists.

If the continuing child attains the maximum \(t\), the two sibling integrals give \(J(s,t)^2\). If a sibling attains it, its factor \(P(s)\) times the continuing child's available length \(t-s\) is at most \(J(s,t)\). The other sibling gives a second \(J(s,t)\). Summing the three choices of maximum and restoring the three densities costs at most \(6D^{-1}P(t)J(s,t)^2\,dt\) per step. The ratios in \eqref{eq:sibling} telescope. Using \(a(s)\le a(t)\) and integrating over ordered times bounds the path probability by
\[
 \frac{(1+T)^2}{D^n n!}
 \left(6\int_0^T P(u)(1+a(u))^2\,du\right)^n .
\]
The integral of \(P(u)(1+a(u))^2\) equals \(((1+a(T))^3-1)/3=O(\log(2+T))\). Summing over at most \((3D)^n\) paths and over \(n\) gives a polynomial in \(2+T\). Each event opens at most three rows. On entry the row's child clocks are fresh, so it adds at most \(3D\tau^3=3T^3\) registrations in expectation. This proves the polynomial estimate.
\end{proof}

\clearpage
\section{What a failed test reveals}\label{sec:posterior}
We now run the search in the cube. Different branches may ask about the same edge. For example, if \(e,f,g\) fail a joint activity test and \(e\) is later found active, we know that \(f,g\) cannot both be active. Learning which of them is inactive would change the conditional law of subsequent tests.

Use only queries asking whether all labels in a specified set are active. A label is a cube edge. On a positive answer, register the labels as active and read their clocks. On a negative answer, record only that bit. We may start with certain labels fixed inactive and others registered active. Delete any negative constraint already satisfied by a fixed inactive label and remove registered active labels from all remaining constraints.

\begin{lemma}[Conditional activity]\label{lem:posterior}
After any feasible history, the remaining activity bits have the independent Bernoulli law of parameter \(\tau\) conditioned on
\[
 \mathcal C=\bigcap_j\{W_j\text{ is not entirely active}\},
\]
where the \(W_j\) are the remaining nonempty constraints. For a set \(W\) of \(r\) remaining labels, write \(E_W\) for joint activity. Then
\begin{equation}\label{eq:posterior}
 \tau^r\left(1-\sum_{j:W_j\cap W\ne\varnothing}
 \tau^{|W_j\setminus W|}\right)
 \le \Pr(E_W\mid\mathcal C)\le \tau^r.
\end{equation}
\end{lemma}
\begin{proof}
Generate activity first, assigning independent uniforms on \([0,\tau]\) as the clocks of active labels. Each next query is determined by the observations so far. Thus the recorded answers impose exactly the stated constraints on the remaining bits. Reading active clocks puts no further restrictions on those bits. The same conclusion holds with independent private randomness used to choose queries.

For the upper bound, forcing the bits in \(W\) to one can only decrease the chance of a decreasing event such as \(\mathcal C\). For the lower bound let \(\mathcal C_0\) consist of the constraints disjoint from \(W\). Conditional on \(\mathcal C_0\), the event \(E_W\) has probability \(\tau^r\). Given both, a constraint meeting \(W\) fails with probability at most \(\tau^{|W_j\setminus W|}\) by the same monotonicity. Use the union bound and divide by \(\Pr(\mathcal C\mid\mathcal C_0)\le1\).
\end{proof}

\noindent A constraint contained in \(W\) costs one inside the sum. Every other constraint meeting \(W\) costs at most \(\tau\). We therefore count containments separately. This distinction will allow a comparison even after many previous searches.

\clearpage
\section{Comparing one or two decisions}\label{sec:compare}
Fix one or two distinct edges as roots and condition on their activity and clocks. There are no other observations yet. We compare their decisions with independent trees, using the same root clocks. Evaluate the roots successively with a shared cap \(B\). We call a square \emph{discovered} when a positive triple test attaches its three new labels to the current row.

\lead{Which comparisons are safe?}
Scan each nonparent square of an opened row exactly once. Treat a triple as unsafe if it contains a registered label, including a root, or if registering its three labels would complete any additional square in the registered set. This check uses only the labels, before asking the activity question. On either side, a positive answer at an unsafe test ends the comparison. Two negative answers allow the scan to continue.

For a safe triple, the real conditional probability \(p\) of a positive answer is at most \(q=\tau^3\) by Lemma~\ref{lem:posterior}. If the real answer is positive, also answer positively on the tree and use the same fresh clocks. Otherwise answer positively on the tree with probability \((q-p)/(1-p)\), using private randomness. In that case stop on disagreement. This gives the correct conditional law on each side with disagreement probability \(q-p\). At unsafe tests draw the two answers separately from their conditional laws. In all cases auxiliary randomness uses only the real information already recorded. Unread tree coordinates remain independent, and either side can be completed from its conditional law after stopping.

\lead{Why the comparison is exact until it stops.}
Initially there is no fully registered square. Each safe positive creates just its discovered square. Thus a newly opened label has only its parent among already discovered incident squares. A later discovery using that label as a child would have been unsafe. During its own scan any new discovered squares through it have already been tested. Hence an unscanned nonparent triple contains at least one unregistered child. On the real side even an unsafe test therefore succeeds with probability at most \(\tau\).

On completion without a stop, the two calculations give the same decisions. In the cube a negative triple cannot block by \(\tau\), a positive triple has all its clocks recorded and the parent square cannot block a child reached by descent. The merged evaluation therefore determines the genuine decisions, by induction in clock order. In particular no decision outside the observed information has been used as a conditioning event.

\lead{Charging the risk.}
We bound the sum of conditional probabilities of first failure along each possible search up to stopping. Taking expectations of these sums bounds the total failure probability, since a query contributes only on histories that reach it. This lets us count with the final set of labels on each stopped path even though the probabilities use the history at the time of the query.

\clearpage
\subsection{The error for fixed roots}\label{sec:fixed}
There are at most \(B\) opened rows and at most \(B\) registered labels. Within a row, distinct child triples are disjoint by linearity. We first bound the contribution of a single row.

\lead{Unsafe triples.}
At most \(B\) squares through the row meet a registered child, since the two labels determine the square. For an extra square completed by a proposed triple of new labels, exactly one of the extra square's labels is new. Indeed two shared labels would force it to be the proposed square. The other three labels are already registered. Choose two of those three, which determine the extra square. Choose its new label in at most four ways. This label and the row determine the proposal. Thus there are \(O(B^2)\) unsafe tests. On either side a positive answer has probability at most \(\tau\), giving total risk \(O(B^2\tau)\).

\lead{Safe triples.}
Each child and each earlier row determine at most one square, so at most \(3B\) earlier negative constraints meet a proposal. Those not contained in it contribute \(O(B\tau^4)\) to \(q-p\) by \eqref{eq:posterior}. There are at most \(D\) proposals.

A contained triple of size three would repeat a test. The triple determines its square and the row is the remaining edge, scanned only once. A shorter constraint comes from a test with at least one child now registered. Its earlier row and that child determine the test, giving \(O(B^2)\) possibilities. Each original test can meet at most three proposals in this row. These counts include constraints shortened during the scan, since a registered label remains registered. Containments therefore cost \(O(B^2\tau^3)\) per row.

\begin{proof}[Conclusion of the proof of Proposition~\ref{pr:early}]
If the cap is reached before any other failure, the uncapped tree count exceeds \(B-3\). By Lemma~\ref{lem:work} and Markov's inequality its probability is at most
\begin{equation}\label{eq:cap}
 R=\frac{135(2+d\tau^3)^{135}}{B}\qquad(B\ge6).
\end{equation}
Summing over rows, the total comparison error is
\[
 O(B^3\tau+B^2D\tau^4+B^3\tau^3+R)=o(D^{-2\gamma/3})=o(b^2).
\]
Indeed \(R=O(d^{135\gamma-\beta})\) and the other terms are \(O(d^{-1/4})\). By \eqref{eq:alpha}, \(b\sim D^{-\gamma/3}((\gamma/3)\log D)^{1/3}\). Averaging the root clocks and restoring the activity probabilities gives, uniformly for distinct \(e,f\),
\[
 \Pr(e\in S)=\tau(b+o(b^2))\sim\alpha,\qquad
 \Pr(e,f\in S)=\tau^2(b^2+o(b^2))\sim\alpha^2.
\]
The diagonal terms total \(O(m\alpha)\), with \(m\alpha\to\infty\). Thus \(\operatorname{Var}|S|=o((m\alpha)^2)\), proving \eqref{eq:early} by Chebyshev's inequality.
\end{proof}

\clearpage
\section{Finding an obstruction at a vertex}\label{sec:geometry}
Now fix \(o,I\) as in Proposition~\ref{pr:star} and condition on \(L_I\). We want to test a positive fraction of all \(\binom{t}{2}\) pairs, each with a conditional success probability of order \(\alpha^2\). A bound in terms of the total number of registered labels would deteriorate too quickly. The key is to count only labels involving one of the two directions currently being tested.

\lead{Layers and supports.}
Put \(J=[d]\setminus I\). The layer of a vertex \(v\) is \(v\cap I\). The \emph{support} of an edge is the union of its endpoints' layers. For \(p=\{i,j\}\subseteq I\), call edges of the induced subgraph on the three layers
\[
 \{i\},\quad\{j\},\quad\{i,j\}
\]
\emph{inside} for \(p\). These include its two roots. A square through an inside edge is internal if all its edges are inside, and boundary otherwise. There are at most \(t\) boundary squares through an inside edge, since translation in any second direction in \(J\) preserves all layers.

\begin{lemma}[Locality of square tests]\label{lem:geom}
Suppose every row opened in a trial is inside for its own pair.
\begin{enumerate}\tightlist
\item Through an inside edge for \(p\), at most one square has any edge whose support misses \(p\). That square has just one such edge. If a row in any trial has tested an inside edge for \(p\) as a child, all four supports in that test meet \(p\).
\item In any square through a root of \(p\), except the square through \(o\), at least two further edges have support containing \emph{both} \(i\) and \(j\).
\end{enumerate}
\end{lemma}
\begin{proof}
Both edges adjacent to the given inside edge touch a nonempty layer contained in \(p\). For an inside edge in a direction from \(J\) the opposite edge misses \(p\) only if the original layer is a singleton \(\{k\}\) and the translation flips \(k\). In that case the opposite edge is on the empty layer and the two crossing edges join the empty and singleton layers. None of those three edges can be an inside row for any pair. For an inside crossing edge, say from \(\{i\}\) to \(p\) in the layer notation, its opposite still flips \(j\). This proves the first assertion.

At a root, a second direction in \(J\) gives a translated root and an edge on the doubleton layer. A second direction \(k\in I\setminus p\) gives two edges incident to the tripleton layer \(p\cup\{k\}\). The only remaining square goes through \(o\) and contains both roots and two fixed inactive edges.
\end{proof}

\noindent The distinction between meeting a pair and containing it matters. For example, an edge in direction \(k\in J\) on layer \(\{i\}\) belongs to the regions of many pairs \(\{i,j\}\). A query involving it can affect all of them. In contrast, if a registered edge has support \(\{i,j\}\), it singles out just one pair by containment.

\clearpage
\subsection{Selecting and testing a pair}\label{sec:select}
Charge each distinct registered active label once to each direction in its support. This includes every opened row. Define
\[
 H=\lceil d^{3\beta}\rceil.
\]
An untried pair \(p=\{i,j\}\) is \emph{clean} if each of its directions has charge at most \(H\) and no registered label has support containing both. Choose the lexicographically first clean pair. A trial consists of the following steps.
\begin{enumerate}\tightlist
\item Test the two roots for joint activity. On a negative answer record only that answer and end the trial. On a positive answer register the roots and read their clocks. Call this an \emph{active trial}.
\item In an active trial evaluate both roots by the merged search with a fresh cap \(B\) on work in this trial. In addition to the unsafe tests of Section~\ref{sec:compare}, treat every boundary square as unsafe. The test for an extra completed square includes all previously registered labels. Test even unsafe triples for activity. A negative answer allows the scan to continue. A positive answer on an unsafe triple ends the trial immediately after registering any newly revealed labels.
\item Stop the trial also if the cap is reached. Count a success only when both evaluations finish normally and both roots enter. Keep all real observations, including those of interrupted trials.
\end{enumerate}
Thus only inside rows are opened. A previously registered label cannot be opened again in a later trial, since the new roots are clean and a repeated child makes a test unsafe. Every label registered has support of size at most three, because a boundary translation adds at most one coordinate. Each active trial adds at most \(B\) labels and at most \(3B\) total charge. A negative root test adds no charge.

\lead{The two roots are still likely to be active.}
Fix any feasible history \(\mathcal F\) at the start of a clean trial. Neither root is registered or fixed inactive. Negative pair tests for other pairs use disjoint labels. By Lemma~\ref{lem:geom}(1), each earlier row that tested a root has support meeting \(p\), so only \(O(H)\) negative tests meet the roots. None reduces to a subset of the two roots. The central square has fixed inactive edges. Every other square through a root has two further edges with support containing \(p\), by Lemma~\ref{lem:geom}(2). Neither can be a registered row or child, and neither is the other root. Hence \eqref{eq:posterior} gives
\begin{equation}\label{eq:two}
 \tau^2(1-O(H\tau))\le \Pr(\text{active trial}\mid\mathcal F)\le \tau^2 .
\end{equation}
Conditional on this positive answer the two clocks are fresh independent uniforms on \([0,\tau]\). The same geometric argument shows that registering the two roots cannot complete a square.

\clearpage
\section{A uniform bound after earlier trials}\label{sec:uniform}
Fix an active trial and its root clocks. Compare with two independent trees retaining all \(D\) root and \(D-1\) nonroot positions, including those corresponding to boundary squares. Use the coupling of Section~\ref{sec:compare} only to analyse the current trial. A disagreement ends the comparison, while the actual trial follows its own rules.

Old labels may already form complete squares. Up to the first unsafe positive, every fully registered square \emph{meeting a new label} is a discovered square of the current search. This holds at the roots by the preceding paragraph and is preserved by the extra-square check. Thus no unscanned nonparent triple of a new row has all its labels registered.

Put \(h=2H+B+6\). Up to stopping there are at most \(h\) registered labels whose support meets \(p\), including at most \(h\) opened rows of this kind. We bound the conditional risks in one current row.

\lead{Boundary squares.}
If no child is registered, a positive answer on either side costs at most \(2\tau^3\) in total, also when a child is fixed inactive. The sum is at most \(2t\tau^3\). Only \(O(h)\) squares meet a registered child, by linearity and the single exception in Lemma~\ref{lem:geom}(1). Each costs at most \(2\tau\), by the preceding invariant and \eqref{eq:posterior}.

\lead{Unsafe internal squares.}
There are \(O(h^2)\) tests meeting a registered child or creating an extra square. In the latter case just one label of that extra square is new. It is inside, so at least two of the three old labels have support meeting \(p\) by Lemma~\ref{lem:geom}(1). These two determine the square. Choosing its new label then determines the proposal through the row. The total cost is \(O(h^2\tau)\).

\lead{Safe internal squares.}
No failed pair test meets an inside triple, since a root edge inside for \(p\) must belong to \(p\) itself. Each child meets at most \(h\) earlier rows in tests, by Lemma~\ref{lem:geom}(1) and linearity. Noncontainments in \eqref{eq:posterior} cost \(O(Dh\tau^4)\) per row. A full triple cannot repeat. For a shorter containment at least one child of the earlier test is now registered. That test used a present inside child, so \emph{all four} of its supports meet \(p\) by Lemma~\ref{lem:geom}(1). The earlier row and its registered child therefore give \(O(h^2)\) choices. Each such test meets at most three proposals in this row, giving cost \(O(h^2\tau^3)\).

As before, count using the final local sets on the stopped path. The old pair witnessing an extra square persists, as does the child witnessing a shortened constraint. No extra factor for the number of times the sets change is necessary.

\clearpage
\subsection{Success probability for one trial}\label{sec:success}
Adding \eqref{eq:cap} to the row bounds, the conditional failure probability of the comparison is at most
\begin{equation}\label{eq:err}
 \varepsilon_D=C_2\big(Bh^2\tau+Bt\tau^3+BDh\tau^4+Bh^2\tau^3+R\big)
\end{equation}
with an absolute constant \(C_2\). This is uniform in the active root times. A normally completed evaluation is valid on the full cube. In particular every boundary triple in an opened row has been tested and found to have an inactive child. Averaging over the clocks and using \eqref{eq:two}, we obtain
\begin{equation}\label{eq:success}
 \Pr(\text{success}\mid\mathcal F)\ge \tau^2(1-O(H\tau))(b^2-\varepsilon_D).
\end{equation}
We need the comparison error to be small relative to \(b^2\), which itself tends to zero. For clarity, the following are the powers of \(d\) in \eqref{eq:err}, up to \(o(1)\) in the exponent.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Source & Term & Exponent \\
\midrule
Registered labels and extra squares & \(Bh^2\tau\) & \(7\beta+\gamma/3-1/3\)\\
Boundary squares & \(Bt\tau^3\) & \(\beta+\gamma-1/3\)\\
Other overlapping constraints & \(BDh\tau^4\) & \(4\beta+4\gamma/3-1/3\)\\
Contained constraints & \(Bh^2\tau^3\) & \(7\beta+\gamma-1\)\\
Work cap & \(R\) & \(135\gamma-\beta\)\\
\bottomrule
\end{tabular}
\end{center}

With \(\beta=1/100\) and \(\gamma=1/136000\), all five powers are strictly smaller than \(-2\gamma/3\), independently of the fixed choice of \(K\). Hence \(\varepsilon_D=o(b^2)\). Also \(H\tau=o(1)\). We conclude from \eqref{eq:success} that for every feasible history at a clean pair,
\begin{equation}\label{eq:uniform}
 \Pr(\text{success}\mid\mathcal F)\ge \alpha^2/2
\end{equation}
for sufficiently large \(d\).

\lead{Why the first query matters.}
The chance of paying for a full trial is at most \(\tau^2\) by \eqref{eq:two}, even though the chance of success is at least \(\alpha^2/2\). Only active trials can use up directions by increasing their charge. If we tested one root at a time and kept every positive label, the corresponding budget could be of order \(\tau\) per trial. The next argument uses the smaller budget to keep enough pairs available.

\clearpage
\section{From individual trials to an exponential bound}\label{sec:tail}
\begin{proof}[Proof of Proposition~\ref{pr:star}]
All probabilities here are conditional on \(L_I\). Set
\[
 L=\lfloor t^2/8\rfloor,\qquad N=\lceil 2L\tau^2\rceil .
\]
Run at most \(L\) trials. Stop on success, on exhaustion of clean pairs, or when the active count first exceeds \(N\).

\lead{There are enough pairs.}
As long as there have been at most \(N\) active trials, the number of directions of charge greater than \(H\) is at most \(3BN/H=o(t)\), since \(L\tau^2\to\infty\) and
\[
 \frac{Bt\tau^2}{H}=O_K\big(d^{-2\beta+2\gamma/3}(\log d)^{1/3}\big)=o(1).
\]
Thus such directions exclude \(o(t^2)\) pairs. At most \(3BN=o(t^2)\) more pairs lie in supports of registered labels, since each support has size at most three and \(B\tau^2=o(1)\). Together with at most \(L\) already tried pairs these cannot exhaust \(\binom t2\). This is a deterministic count for every history below the active limit.

\lead{Exceeding the active limit is unlikely.}
Let \(X_\ell\) indicate an active trial at step \(\ell\), using zero after stopping, and let \(A=\sum_{\ell=1}^L X_\ell\). By \eqref{eq:two}, conditional on the past the expectation of \(2^{X_\ell}\) is at most \(1+\tau^2\). Iterating and applying Markov's inequality gives
\[
 \Pr(A>N)\le 2^{-N}(1+\tau^2)^L
 \le \exp\big(-(2\log2-1)L\tau^2\big).
\]

\lead{Missing every pair.}
On each history still running, the next success probability is at least \(\alpha^2/2\) by \eqref{eq:uniform}. Thus the chance of reaching the end of \(L\) trials without success or exceeding the limit is at most \((1-\alpha^2/2)^L\). If there is no pair with both roots in \(S\), success is impossible. Therefore the left side of \eqref{eq:star} is at most
\[
 \exp\big(-(2\log2-1)L\tau^2\big)+\exp(-L\alpha^2/2).
\]
Since \(\tau\ge\alpha\), \(L\sim t^2/8\) and \(t^2\alpha^2\to\infty\), this proves \eqref{eq:star} for an absolute \(c_0>0\). The trials need no independence assumption.
\end{proof}

This completes the proof of Theorem~\ref{th:main} by the reduction on page~\pageref{pr:star}. The upper bound concerns the total edge count. The exceptional vertices in that reduction need not have small late degree.

\clearpage
\appendix
\section{An explicit bound for the search}\label{app:work}
Here are the constants in Lemma~\ref{lem:work}. We use unscaled times, \(d\ge4\) and \(\tau^3\le1/2\). Set
\[
 r=d^{-1/3},\qquad A(x)=D^{-1/3}a(D^{1/3}x),\qquad
 V(x)=A'(x)=(1-A(x)^3)^{d-2},\qquad Y=2+d\tau^3 .
\]
Since \(V(x)\le\exp(-dA(x)^3/2)\) and \(A(x)\le x\), differentiating gives
\[
 \frac{d}{dx}\exp(dA(x)^3/2)\le 3d\tau^2/2\qquad(0\le x\le\tau).
\]
It follows that \(\exp(dA(\tau)^3/2)\le1+3d\tau^3/2\le Y^2\), so \(dA(\tau)^3\le4\log Y\).

\lead{Counting paths with specified maxima.}
In the calculation of Section~\ref{sec:work}, specify at each step which of the three children attains the maximum as well as which one continues. The probability of no earlier blocker in the other groups is at most \(2V(t)\) since \(1-A(t)^3\ge1/2\). The sibling estimate in unscaled time is
\[
 A(s)+(t-s)V(s)\le \frac{r+t}{r+s}(r+A(s)),
 \qquad H_0(x)=\frac23\big((r+A(x))^3-r^3\big).
\]
The inequality follows from \((r+s)V(s)\le r+A(s)\). After bounding \(A(s)\le A(t)\) the step density is at most \(((r+t)/(r+s))^2 H_0'(t)\). Thus, with weight \((r+t_1)^{-2}\), the integral of the necessary path conditions for a fixed length-\(k\) choice is at most \(r^{-2}H_0(\tau)^k/k!\). For the empty path take \(t_1=0\).

By \((r+A)^3\le4(r^3+A^3)\), we have \(9dH_0(\tau)\le18+96\log Y\le132\log Y\). In fact \(9dH_0(\tau)\le 18+24dA(\tau)^3\) and \(18\le36\log Y\). Removing the weight costs a prefactor \((r+\tau)^2/r^2\le Y^2\). Summing over at most \((9d)^k\) choices and over all \(k\) gives the explicit sum
\[
 \left(\frac{r+\tau}{r}\right)^2 \sum_{k\ge0}\frac{(9dH_0(\tau))^k}{k!}
 \le Y^2\exp(132\log Y)=Y^{134}.
\]

\lead{Rows and labels.}
Charge one unit for the root label. For each path satisfying the necessary conditions, charge three units plus nine per active triple in the final continuing child's row. Use the root row for the empty path and no triples at a leaf. All opened rows are covered since the final choice runs over all three children. Their terminal row triples remain fresh under the path conditions, which use no descendants of the designated child at the last step. The expected count per tree is at most
\[
 1+(3+9d\tau^3)Y^{134}\le10Y^{135}.
\]
Summing over the two trees proves \eqref{eq:work} with no dependence on the depth cutoff.

\clearpage
\linespread{1}\selectfont
\setlength{\parskip}{.2em}
\section{Formalization of the terminal bound}\label{app:lean}
The Lean~4.34.1 formalization proves Theorem~\ref{th:main} for the successive uniform choices. The links below refer to a single \href{https://github.com/ChanTinPing/QRS/tree/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/Cube}{revision of the proof}. The final declaration is
\begin{center}
\lean{UniformStep}{\texttt{Response.Cube.Sequential.johnson\_pinto\_steps}}.
\end{center}
\lead{Model.}
\lean{Process}{The permutation model} records each edge at its endpoint with the changed bit zero. The scale is \(2^d\exp((2\log d+\log\log d)/3)\), equal to the scale in the theorem for \(d>1\). The \lean{Legal}{stepwise expectation} averages over the legal missing edges and stops when none remain. The \lean{Cycles}{cycle equivalence} identifies these choices with avoidance of all four-cycles. The theorem \lean{UniformStep}{\texttt{uniform\_order}} identifies the two probabilities for every terminal event.

\lead{Proof.}
The \lean{Link}{reduction for the permutation model} takes two finite search constructions. The \lean{PrefixRun}{one- and two-root search} and the \lean{StarRun}{search after an admissible history} supply both, giving \lean{StarRun}{\texttt{Response.Cube.johnson\_pinto}} without hypotheses. The proof uses a \lean{Sampling}{random prefix} of the permutation and \lean{RankReveal}{relative orders} of active labels. It controls the \lean{Budget}{finite work count}, the bound for \lean{Kernel}{negative tests} (\texttt{negative\_tests}, equation~\eqref{eq:posterior} here), \lean{Geometry}{support intersections} and \lean{Stopping}{stopped trials}, then combines \lean{Moments}{moment bounds} with the \lean{Endpoint}{terminal count}.

The formal argument uses \lean{Cavity}{constant-factor estimates} for the tree at the cutoff. Equation~\eqref{eq:alpha} gives a sharper asymptotic in the written proof. The formal statement requires only the two-sided terminal bound. The \href{\repo/papers/cube/VERIFICATION.md}{proof inventory} and \href{\repo/VERIFICATION.md\#greedy-processes}{build and axiom-check instructions} locate the sources and the recorded verification.

Build \texttt{Response.Cube.UniformStep}, then run these checks in a fresh file.
\begin{verbatim}
import Response.Cube.UniformStep
#check Response.Cube.Sequential.johnson_pinto_steps
#print axioms Response.Cube.Sequential.johnson_pinto_steps
\end{verbatim}

\renewcommand{\refname}{References}
\phantomsection

\end{document}